\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A divisor of the short variable in bilinear sums over arithmetic progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\SW}{Siegel--Walfisz}
\newcommand{\cD}{\mathcal D}

\newcommand{\cK}{\mathcal K}
\newcommand{\wh}{\widehat}
\newcommand{\ov}{\overline}
\newcommand{\cond}{\operatorname{cond}}

\newcommand{\Lx}{\mathcal L}
\newcommand{\ellx}{\ell}
\begin{document}
\begin{center}
{\LARGE\bfseries A divisor of the short variable in bilinear sums\\[3pt]
over arithmetic progressions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $MN=x$. Consider a bilinear sum with coefficients
$\alpha_n\beta_m$, $n\sim N$, $m\sim M$, in the class
$mn\equiv a\bmod q$ for a fixed nonzero integer $a$. We give
an estimate beyond the square root in which a divisor is required
of $n$ and the moduli are unrestricted. For example, take
$N=x^{0.18}$ and suppose each $n$ in the support has a divisor
in $[x^{0.085},x^{0.175}]$. We obtain a saving of an arbitrary
power of $\log x$ in the sum of absolute discrepancies over
$q\le x^{0.50025}$ coprime to $a$. The coefficients are
divisor-bounded, either sequence satisfies a Siegel--Walfisz
condition, and $\alpha_n$ may depend jointly on both factors of $n$.

The proof keeps a chosen divisor common to two copies in the
dispersion method. This reduces one denominator in the estimate of
Deshouillers and Iwaniec. The divisor can be recovered up
to divisor multiplicity from the new denominator. Removing characters of small conductor gives
a power saving without any equidistribution hypothesis.

For two $1$-bounded sequences with the same Siegel--Walfisz
alternative, no support condition is needed for an error
$O(x(\log\log x)^2/\log x)$ summed over all moduli up to
$\sqrt x(\log x)^b$, for each fixed $b>0$. Here
$x^\sigma\le N\le x^{1/5-\sigma}$ with $\sigma>0$ fixed.
The error is still $o(x)$ up to
$\sqrt{x}\exp(o(\sqrt{\log x}))$.
\end{abstract}

\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.15em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{How the short variable factors}\label{sec:results}

Suppose a coefficient $\alpha_n$ is supported on products
$n=uv$ of two primes of size about $x^{0.09}$. A sign is
assigned to each pair. The signs may form an arbitrary
symmetric matrix. Can one use the factorization of $n$ in a
distribution estimate without imposing any structure on this
matrix?

Consider the products $mn$ with $m$ of size about $x^{0.82}$.
Give $m$ any divisor-bounded weight satisfying a
\SW{} condition. We shall prove equidistribution in a fixed
class on average over all moduli up to $x^{0.50025}$. Two
features of the example are useful. A divisor of $n$ can be
chosen from $n$ alone. The complementary divisor is large
enough to leave many choices of $n$ after fixing the first
divisor.

\subsect{Notation}
Write $w\sim W$ for $W<w\le 2W$, $\Lx=\log x$ and
$\ellx=\log\log x$. Let $x=MN$, with complex
sequences $\alpha_n$ on $n\sim N$ and $\beta_m$ on $m\sim M$,
independent of the modulus. A divisor bound means
$|\alpha_n|\le \tau(n)^B$, $|\beta_m|\le\tau(m)^B$ for
a fixed $B\ge0$, with $\tau$ the divisor function. Put
\[
  \Delta_q(w;a)=\ind_{w\equiv a\bmod q}
                  -\frac{\ind_{(w,q)=1}}{\varphi(q)}
                      \qquad ((q,a)=1).
\]
Our \SW{} condition on $\alpha$ at scale $N$ is the following.
For some $B'\ge0$ and every $A>0$,
\begin{equation}\label{sw}
 \left|\sum_{\substack{n\sim N\\(n,s)=1}}\alpha_n\Delta_f(n;b)\right|
          \ll_A N\tau(s)^{B'}(\log N)^{-A}
                \qquad(s,f\ge1,\ (f,b)=1).
\end{equation}
Use the analogous condition at scale $M$ for $\beta$. Constants
may depend on fixed support margins, divisor bounds and any
\SW{} hypotheses in force.

\subsect{A support condition}
Fix $\eps>0$ and let $Z\ge1$. Our assumptions on the support are
\begin{equation}\label{support}
 \begin{gathered}
     x^\eps\le N\le x^{1/5},\\
   \alpha_n\ne0 \ \Longrightarrow\
    \exists\,d_*(n)\mid n,\qquad
     x^\eps\frac{N^6}{x}Z^{64/25}\le d_*(n)
                              \le x^{-\eps}\frac N Z .
 \end{gathered}
\end{equation}
If several divisors qualify, choose any one for each $n$ once
and for all. The divisor may be $1$ when the lower bound permits.

\begin{thm}\label{th:sw}
Assume \eqref{support}, divisor bounds and \eqref{sw} on
either sequence. There exists $\rho>0$ depending only on $\eps$
such that for every $A>0$, uniformly for integers $1\le |a|\le x^\rho$,
\begin{equation}\label{conclusion}
   \sum_{\substack{q\le\sqrt{xZ}\\(q,a)=1}}
      \left|\sum_{n\sim N,\,m\sim M}\alpha_n\beta_m\Delta_q(nm;a)\right|
                    \ll_A x(\log x)^{-A}.
\end{equation}
\end{thm}

For instance, take $N=x^{0.18}$ and $Z=x^{0.0005}$. Before the
margins in \eqref{support}, the two exponents for the divisor are
$0.08128$ and $0.1795$. The interval in the abstract fits with
$\eps=0.003$, and it contains each prime of the opening example
for large $x$. One can also choose the weight after seeing the entire
list of divisors of $n$. There is no condition on the individual
sequences obtained by fixing $d_*(n)$.

\subsect{A power saving}
For $F\ge1$ put
\begin{align}
  P_{q,F}(w;a)&=\frac1{\varphi(q)}
      \sum_{\substack{\chi\bmod q\\ \cond(\chi)\le F}}
                          \ov{\chi(a)}\chi(w),\label{low}\\
  E_{q,F}(w;a)&=\ind_{w\equiv a\bmod q}-P_{q,F}(w;a).\nonumber
\end{align}
Here $\cond(\chi)$ is the conductor, and all characters,
including the principal one, vanish on nonunits. Thus
$E_{q,1}=\Delta_q$ for $(q,a)=1$.

\begin{thm}\label{th:project}
Assume \eqref{support} and divisor bounds. For every sufficiently
small fixed $\rho>0$ in terms of $\eps$, there is an $\eta>0$
depending on $\eps,\rho$ such that, uniformly for $1\le |a|\le x^\rho$,
\begin{equation}\label{project}
  \sum_{\substack{q\le\sqrt{xZ}\\(q,a)=1}}
  \left|\sum_{n\sim N,\,m\sim M}\alpha_n\beta_m E_{q,x^\rho}(nm;a)\right|
                          \ll x^{1-\eta}.
\end{equation}
\end{thm}

\subsect{A shorter complementary divisor}
We can relax the upper bound on the divisor at the cost of
a weaker saving. Write the new support condition as
\begin{equation}\label{supportlog}
 \begin{gathered}
   x^\eps\le N\le x^{1/5},\\
   \alpha_n\ne0 \ \Longrightarrow\
    \exists\,d_*(n)\mid n,\qquad
    x^\eps\frac{N^6}x Z^{64/25}\le d_*(n)\le\frac{N}{Z\Lx^E}.
 \end{gathered}
\end{equation}
A prime factor of $n$ just above $2Z\Lx^E$ could thus serve
as the complement $n/d_*(n)$.

\begin{thm}\label{th:poly}
Fix $\eps>0$ and assume divisor bounds with exponent $B$.
For any $A>0$ there is $C_0$ such that for each fixed
$C\ge C_0$, and $E$ sufficiently large in terms of $A,B,C$,
condition \eqref{supportlog} implies
\begin{equation}\label{poly}
 \sum_{\substack{q\le\sqrt{xZ}\\(q,a)=1}}
 \left|\sum_{n\sim N,\,m\sim M}\alpha_n\beta_m E_{q,\Lx^C}(nm;a)\right|
                       \ll x\Lx^{-A}
\end{equation}
for $1\le |a|\le x^\rho$, where $\rho>0$ can be taken to
depend only on $\eps$. The exponents $C_0,E$ may be taken
independent of $\eps$. If either sequence satisfies \eqref{sw},
the same conclusion holds with $\Delta_q$ in place of
$E_{q,\Lx^C}$.
\end{thm}

\subsect{All supports}
On a single dyad put
\[
  \cD(Q,F)=\sum_{\substack{q\sim Q\\(q,a)=1}}
          \left|\sum_{n\sim N,\,m\sim M}
                           \alpha_n\beta_m E_{q,F}(nm;a)\right|,
       \qquad T(Q)=\ellx+\log^+(Q^2/x)
\]
where $\log^+(y)=\max(0,\log y)$. For two sequences bounded
by $1$ in absolute value the elementary estimate for
$\cD(Q,1)$ is $O(x)$ for $Q\le M$.

\begin{thm}\label{th:all}
Fix $0<\sigma\le 1/100$ and assume
\[
 x^\sigma\le N\le x^{1/5-\sigma},\qquad
 1\le Q\le x^{1/2+\sigma/10},\qquad |\alpha_n|,|\beta_m|\le1.
\]
There is $\rho>0$ depending only on $\sigma$ such that,
for $1\le |a|\le x^\rho$ and $1\le F\le x^\rho$,
\begin{equation}\label{unrestricted}
           \cD(Q,F)\ll x\left(\frac{T(Q)}{\sigma\Lx}+\frac1F\right).
\end{equation}
The constant is absolute for $x$ sufficiently large in terms
of $\sigma$.
\end{thm}

\begin{cor}\label{cor:all}
Under these hypotheses, if either sequence satisfies \eqref{sw},
then
\begin{equation}\label{alldyads}
    \cD(Q,1)\ll \frac{x T(Q)}{\sigma\Lx},\qquad
    \sum_{\substack{q\le Q\\(q,a)=1}}
          \left|\sum_{n\sim N,\,m\sim M}
                 \alpha_n\beta_m\Delta_q(nm;a)\right|
                  \ll_\sigma \frac{x T(Q)^2}{\Lx}.
\end{equation}
In particular the latter sum is $o(x)$ if
$Q\le\sqrt x\exp(o(\sqrt{\Lx}))$.
\end{cor}

For $Q=x^{1/2+\delta}$ with fixed positive $\delta$, the
dyadic estimate for $\cD(Q,1)$ retains a term of order
$x\delta/\sigma$.
In particular, the corollary gives no relative saving on a pair
of sequences supported on primes. Throughout, the integer $a$
is common to the moduli.

All results allow a common decreasing region in the sum over
$(n,m)$, for instance $nm\le y$. Here a decreasing region
contains every smaller pair in the rectangle, with comparison
in both coordinates. For the conclusions that use \eqref{sw}
we then ask for it on every subinterval of the relevant dyad,
keeping the original scale on the right. We give this extension
in Section~\ref{sec:cuts}.

\section{The place of the divisor}\label{sec:comparison}

The distribution of a convolution in a fixed class is a basic
problem in Linnik's dispersion method. For the background see
Fouvry \cite{Fou84,Fou87}, Bombieri, Friedlander and Iwaniec
\cite{BFI}, and Fouvry and Radziwi\l\l\ \cite{FRunbalanced}.
In particular the proof of Proposition~8.1(iii) in
\href{https://arxiv.org/abs/1811.08672v1}{the preprint version}
of \cite{FRunbalanced} records the range from
\cite[Th\'eor\`eme 1]{Fou84}
\[
  Q\le x^{-\eps}\min\big(\sqrt{Nx},x^{5/8}N^{-3/4}\big)
                            \qquad(N>x^\eps).
\]
The second expression reaches $\sqrt x$ before the margin at
$N=x^{1/6}$. For much shorter variables there are stronger
estimates in the modulus aspect. For instance
\cite[Corollary 1.4]{PascadiFractions} gives
$Q\le x^{207/389-\eps}N^{-468/389}$ with a short
\SW{} sequence, under the size hypotheses there. This includes
$N$ as small as $\exp((\log x)^\eps)$.
The interpolation between lengths is important here. Our result
for $N>x^{1/6}$ uses either a restriction on the support of the
coefficient or a weaker error term.

\subsect{Which integer has to factor}
Many estimates exploit a divisor of the modulus, including
\cite[Theorem 1.1]{MayI}. The power saving after removing small
conductors has a precedent in the dispersion estimates of
Drappeau \cite[Section 5]{Drap}. In particular the sum in
\cite[Theorem 5.1]{Drap} is signed in the modulus. Here we retain
the absolute value for each modulus. Our analytic inputs are the
large sieve and the estimate for sums of Kloosterman sums of
Deshouillers and Iwaniec \cite{DI82}, in the version with
congruence conditions and explicit exceptional spectrum exponent
of Lichtman \cite[Theorem 1.8]{Licht}. Li \cite[Proposition 8.1]{LiMulti} uses that
exponent in a Fouvry estimate with two factors of the
modulus. For instance, if the first has bounded size and
the second size $\sqrt{x}$, the inequalities in (39) there
require $N\le x^{1/6}$ before the margins. We use $\theta=7/32$ in
the convention of \cite{Licht}.

For the comparison with the calculation below, see in particular
\href{https://arxiv.org/abs/2006.06572v2}{Sections 14--15 of
the preprint of Maynard} \cite{MayI}. After Cauchy's inequality
in $m$ and Poisson summation, the phases in the simplest coprime
case have the form
\[
      \e_{b r_2}\big(ah(b-c)\ov{c r_1}\big),
       \qquad b,c\sim N,\quad r_i\sim Q,\quad
                       0<|h|\lesssim Q^2/M,
\]
up to a small real phase. Here $\e(t)=\exp(2\pi i t)$,
$\e_j(t)=\e(t/j)$, and an overline in a modular fraction is an
inverse at the indicated modulus. The two integers $b,c$ are the
two copies of the short variable. Write $b=du$, with $d$ the
chosen divisor, before taking the next square. For two terms
with the same $d$ we can use
\[
               \frac{bb'}d\,r_2=d u u' r_2
\]
as the common denominator. It need not be the least one.
Putting $t=bb'/d$ also gives $d\mid t$. Thus the gain in the
size of the denominator is compatible with summing the labels
$d$ back into the coefficients of a single spectral estimate.

\subsect{Two competing bounds}
At this second square one must control the terms with zero
numerator as well. If $d\sim D$, the two bounds, relative to
the target at that stage and ignoring small losses, will be
\begin{equation}\label{preview}
      \frac{ZD}{N},\qquad Z(Y+Y^{1-\theta}),\qquad
                   Y=\frac{N^3}{\sqrt{xD}} .
\end{equation}
The first favors small $D$, the second large $D$. Solving the
two inequalities with a margin gives \eqref{support}. Comparing
the two ends of the interval requires
$N^5 Z^{1+64/25}\le x^{1-2\eps}$, explaining why the method
approaches the fifth power threshold. We prove
\eqref{preview} for the full dispersion sum, including repeated
prime factors, in Sections~\ref{sec:square}--\ref{sec:saving}.
The first bound in \eqref{preview} admits a logarithmic
margin in place of a power margin. This leads to
Theorem~\ref{th:poly}. After a discussion of decreasing
regions in Section~\ref{sec:cuts}, Sections~\ref{sec:sifted}--\ref{sec:effects}
then pass to unrestricted bounded coefficients.

\section{The first square}\label{sec:square}

We prove Theorems~\ref{th:project} and \ref{th:poly} together.
Write $X_0=x^\rho$, where $\rho$ is sufficiently small in terms
of $\eps$. We use the pairs
\[
  (W,U_0)=(X_0,x^\eps) \quad\text{or}\quad
              (W,U_0)=(\Lx^C,\Lx^E).
\]
Here $W$ is the conductor cutoff and $d_*(n)\le N/(ZU_0)$.
In either case $|a|\le X_0$. The notation $x^{o(1)}$ in upper
bounds allows losses $O_\kappa(x^\kappa)$ for every fixed
$\kappa>0$. We will use it only in terms with a power margin.
We may suppose the support nonempty. This gives
$Z\le N$ and $\sqrt{xZ}\le x^{3/5}$.

\subsect{A bound at one integer}
For $w\asymp x$ an integer and $F\ge1$ we have
\begin{equation}\label{atom}
    \sum_{\substack{q\le x\\(q,a)=1}}
      \big(|P_{q,F}(w;a)|+|E_{q,F}(w;a)|\big)
           \ll \tau(w-a)\Lx^3.
\end{equation}
The indicator costs at most $\tau(w-a)$. For the projection
we need only consider $(w,q)=1$. On writing $q=fj$ and
inverting over the conductor $f$, the sum of absolute values
is at most
\[
  \sum_{f j\le x}\frac1{\varphi(fj)}
                    \sum_{d\mid f} d\,\ind_{d\mid w-a}
   \ll \Lx\sum_{d\mid w-a}\ \sum_{k,j\le x}\frac{1}{kj}.
\]
Here $f=dk$, and we used $q/\varphi(q)\ll\Lx$ for $q\le x$.

In the logarithmic assertion we may now assume
$\tau(n)\le\Lx^P$ on the support, with $P$ depending just
on $A,B$. Indeed for fixed $b\ge0$,
\begin{equation}\label{moments}
   \sum_{\substack{n\sim N\\ M/2\le m\le3M}}
        \big(\tau(n)\tau(m)\tau(mn-a)\big)^b
                         \ll_b x\Lx^{O_b(1)} .
\end{equation}
Group by $w=mn$, use multiplicity $\le\tau(w)$ and
$\tau(n),\tau(m)\le\tau(w)$, and apply Cauchy's inequality
and the fixed moments of the divisor function.
Use $\ind_{\tau(n)>\Lx^P}\le\tau(n)\Lx^{-P}$ and
\eqref{atom} to bound the omitted sum. In the power assertion
no such truncation is made.

Write $\mathcal R$ for a loss bounded by $x^{o(1)}$ in the
power assertion and $\Lx^{O_{A,B}(1)}$ in the logarithmic one.
Such losses may change at each occurrence. The exponents in
the logarithmic case are independent of $C,E,\eps$.
Factors of $W$ will be shown separately.

\begin{lem}\label{lem:sieve}
For a dyad $f\sim U$, the contribution of the characters of
these conductors to the sum of absolute values over any moduli
$q\le x$, prime to $a$, is
\begin{equation}\label{sieve}
   \ll (\log x)^{O(1)}
       \left(x/U+\sqrt{x}\,U+\sqrt{xM}+\sqrt{xN}\right)
\end{equation}
under divisor bounds. This applies also to a subinterval of the
conductors in the dyad.
\end{lem}

\begin{proof}
Write $q=fj$, use $1/\varphi(q)\ll(\log x)/(Uj)$, and insert
coprimality to $j$ in each coefficient. Each remaining character
is primitive modulo $f$. For fixed $j$, Cauchy's inequality
and the multiplicative large sieve \cite[Theorem 7.13]{IK} give
\[
       \ll (\log x)^{O(1)}\sqrt{x(M+U^2)(N+U^2)}
\]
for the sum of the absolute products of the character sums
before the factor $1/\varphi(q)$. We used
$\sum_{n\sim N}|\alpha_n|^2\ll N(\log x)^{O(1)}$ and the
corresponding bound for $\beta$. Summing with $1/(Uj)$ gives
\eqref{sieve}.
\end{proof}

For $q\le\sqrt x/W$ all conductors in the discrepancy
$E_{q,W}$ lie between $W$ and $\sqrt x/W$ by orthogonality.
Lemma~\ref{lem:sieve} gives $\ll x\mathcal R/W$ on this range
for $\rho<\eps/4$. Consider one
of the remaining dyads $q\sim Q$. Up to a constant at its ends
we have
\begin{equation}\label{scales}
    \sqrt{x}/W\le Q\le\sqrt{xZ},\qquad
    Z_1=\max(1,Q^2/x),\qquad Q\le\sqrt{xZ_1}\le 2WQ .
\end{equation}
Choose complex $\lambda_q$ of modulus at most one to remove
the absolute values, vanishing on any moduli outside our range
or with $(q,a)>1$.

Take a nonnegative smooth majorant $\psi$ of $\ind_{[1,2]}$,
supported on $[1/2,3]$, with $|\wh\psi(t)|\ll\exp(-c\sqrt{|t|})$
for an absolute $c>0$. Convolve $\ind_{[3/4,9/4]}$ with the
law of a sum of independent variables uniform on
$[-1/(10j^2),1/(10j^2)]$ for $j\ge1$. The sum has absolute
value at most $\pi^2/60$. For $1\le j\le\sqrt{|t|}/4$
each Fourier factor has absolute value at most $1/2$ by
integration. This gives the decay and hence smoothness.
Cauchy's inequality in $m$ reduces
the problem to a suitable saving over $MN^2$ in
\begin{equation}\label{square}
 \mathcal S=\sum_m\psi(m/M)
       \left|\sum_{q\sim Q,\ n\sim N}
                    \lambda_q\alpha_n E_{q,W}(mn;a)\right|^2 .
\end{equation}
Indeed the other factor in the squared bound is
$M(\log x)^{O(1)}$. In the expansion write
\[
   q_1=g r_1,\qquad q_2=g r_2,\qquad
   g=(q_1,q_2),\qquad (r_1,r_2)=1,
\]
with short arguments $n,u$, respectively. Both factors in
$E$ vanish unless $(n,q_1)=(u,q_2)=1$. Keep these conditions
throughout. Set $I_i$ equal to the corresponding indicator
of a congruence in $m$, and $P_i$ equal to the corresponding
projection \eqref{low} with $F=W$.

\section{Common conductors and common factors}\label{sec:projection}

\begin{lem}\label{lem:projection}
In the notation of \eqref{square}, the sum in $m$ against
$\psi(m/M)$ of any of $I_1\ov{P_2}$, $P_1 I_2$, $P_1\ov{P_2}$
equals
\begin{equation}\label{common}
 M\wh\psi(0)\frac{g}{q_1q_2\varphi(g)}
          \sum_{\substack{\chi\bmod g\\ \cond(\chi)\le W}}
                       \chi(n)\ov{\chi(u)}
               +O\big(Q^{-1}W^4 x^{o(1)}\big).
\end{equation}
Here $\wh\psi(t)=\int_\R\psi(y)\e(-ty)\,\dd y$.
\end{lem}

\begin{proof}
Compute the mean over a period $[q_1,q_2]$, the least common
multiple. Expand the indicator, when present, in all characters.
On the units of the period only pairs induced by the same
primitive character survive. Its conductor divides $g$ and is
at most $W$. The two factors in $a$ cancel. The proportion of
units divided by $\varphi(q_1)\varphi(q_2)$ equals
$g/(q_1q_2\varphi(g))$.

To estimate the error in using this mean, consider first
$I_1\ov{P_2}$. Replace each character in $P_2$ by its inducing
character and the indicator of coprimality to $q_2$. Expand
the latter by M\"obius inversion. The intersection with the
class modulo $q_1$ is empty or a single progression. The
remaining character on its indices has period at most $W$.
Hence the weighted sum differs from its mean times
$M\wh\psi(0)$ by $O_\psi(W)$ per divisor and character, by
partial summation. There are at most $W\tau(q_2)$ characters
before division by $\varphi(q_2)$. The other mixed term is
the same. With both projections, the primitive product has
period at most $W^2$ on the resulting progression, with both
totients in the denominator. This proves \eqref{common}.
\end{proof}

All these errors sum to $\ll QN^2W^4x^{o(1)}$, which is
acceptable as $Q\ll x^{3/5}$ and $M\ge x^{4/5}$.

\subsect{Large common factors of the moduli}
For $g>W$ we bound the three terms of Lemma~\ref{lem:projection}
separately from $I_1I_2$. Using primitivity by inversion gives
\[
  \left|\sum_{\substack{\chi\bmod g\\\cond(\chi)\le W}}
                \chi(n)\ov{\chi(u)}\right|
   \le \sum_{\substack{f\mid g\\ f\le W}}\ \sum_{d\mid f}
                      d\,\ind_{n\equiv u\bmod d}.
\]
Summing first over $n,u\sim N$ gives $\ll N^2\tau(g)^2$ since
$W\le N$. Thus \eqref{common} contributes
$\ll MN^2\mathcal R/W$ including the weights.
Indeed there are $O((Q/g)^2)$ pairs for each $g\le 2Q$,
and $\sum_{g>W} \tau(g)^2/g^2\ll W^{-1}(\log(2W))^3$.

The term $I_1 I_2$ requires $n\equiv u\bmod g$.
We record a useful estimate for any set of $T$ triples
$(m,n,u)$ with $M/2\le m\le3M$, $n,u\sim N$. Given a triple,
the number of choices of $q_1,q_2$ is at most
$\tau(mn-a)\tau(mu-a)$. Hence the terms from the set,
including the weights, cost
\begin{equation}\label{triples}
                   \ll \mathcal R(TMN^2)^{1/2}
\end{equation}
by Cauchy's inequality and \eqref{moments} with $b=4$.
For $g>W$ fix $m,n$ and take $g\mid mn-a$.
Over all such $g$ there are at most
$\tau(mn-a)(1+2N/W)$ possible values of $u$.
Thus $T\ll MN^2\mathcal R/W$ and \eqref{triples} gives
$\ll MN^2\mathcal R W^{-1/2}$.

\subsect{Exact cancellation for small common factors}
If $g\le W$, orthogonality turns the main term in \eqref{common}
into
\begin{equation}\label{zero}
              M\wh\psi(0)\frac{g}{q_1q_2}
                             \ind_{n\equiv u\bmod g}.
\end{equation}
The two congruences agree modulo $g$ precisely in this case
of equal residues of $n,u$. Then $I_1 I_2$ detects a single
class modulo $g r_1 r_2$, and \eqref{zero} is its zero frequency.
This cancels in the expansion of \eqref{square}, before using
any property of $\alpha$.

We may discard pairs with $v=(n,u)>W$, or with the powerful
part of $n$ greater than $W$. The latter part is the product
of $p^j$ for $p^j\Vert n$ and $j\ge2$. For the first condition
there are at most $O(\tau(n)N/W)$ values of $u$ at each $n$.
For the second there are $\ll NW^{-1/2}$ values of $n$ since
the sum of reciprocals of powerful integers above $W$ is
$\ll W^{-1/2}$, by writing them as $i^2j^3$ with $j$ squarefree.
Apply \eqref{triples} with $T\ll MN^2\mathcal R W^{-1/2}$
and use $\sum_{q_i\sim Q}g/(q_1q_2)\ll \log x$ for \eqref{zero}.
This costs $\ll MN^2\mathcal R W^{-1/4}$. In particular $n=u$
has been removed.

\section{The phase with repeated prime factors}\label{sec:phase}

We are left with $g,v\le W$, $n\ne u$ and $n\equiv u\bmod g$.
Write
\begin{equation}\label{strip}
 n=v b_0 b=Vb,\qquad u=vc,\qquad
 b_0=\prod_{p\mid v}p^{\operatorname{ord}_p(n/v)},\qquad V=v b_0.
\end{equation}
Every prime of $b_0$ occurs at least twice in $n$, hence $b_0\le W$.
We have $(b,c)=(b,V)=(b_0,c)=1$,
$(V,g r_1r_2)=1$ and
\[
                    k=\frac{b_0b-c}g\in\Z\setminus\{0\}.
\]
Fix $g,v,b_0$ and the two unit classes of $r_1,r_2\bmod V$.
The number of choices is at most $W^7$.

\begin{lem}\label{lem:phase}
Let $m_0$ be a solution of $nm_0\equiv a\bmod q_1$ and
$um_0\equiv a\bmod q_2$. Then
\begin{equation}\label{phase}
 \frac{m_0}{g r_1r_2}\equiv
      \frac{a}{n g r_1r_2}
      -\frac{a\ov{g r_1 b r_2}}{V}
      +\frac{a k\ov{V c r_1}}{b r_2}
                            \pmod 1 .
\end{equation}
A modular fraction with denominator $1$ is zero modulo $1$.
\end{lem}

\begin{proof}
Write $nm_0=a+g r_1 j$ and $um_0=a+g r_2 j'$. Equating two
expressions for $n u m_0$ gives
\[
                  c r_1 j=a k+r_2 b_0 b j'.
\]
Thus $j\equiv ak\ov{cr_1}\bmod br_2$. This uses the entire
product $br_2$, including any repeated primes. Also
$j\equiv-a\ov{g r_1}\bmod V$. Apply the Chinese remainder
theorem to $j/(V b r_2)$, which equals the left side of
\eqref{phase} minus its first term.
\end{proof}

\subsect{Separating the smooth weight}
Set $R=Q/g$. Then
\begin{equation}\label{R}
        \frac{\sqrt{xZ_1}}{2W^2}\le R\le \sqrt{xZ_1}.
\end{equation}
After subtraction of \eqref{zero}, Poisson summation in $m$ leaves
\begin{equation}\label{poisson}
    \frac{M}{g r_1 r_2}
       \sum_{h\ne0}\wh\psi\left(\frac{hM}{g r_1r_2}\right)
                       \e_{g r_1r_2}(h m_0).
\end{equation}
The rapid decay of $\wh\psi$ permits truncation at
$|h|\le H=Z_1 N W$ with error $O_\rho(x^{-10})$ since
$g r_1 r_2/M\le4Z_1 N$, $W\ge\Lx^4$ and we have the
Fourier decay in Section~\ref{sec:square}.
For these frequencies
$|ah|/(n g r_1r_2)\ll X_0^6/x$ by \eqref{R}. Dropping the
first term of \eqref{phase} therefore costs at most
$MN^2 x^{o(1)}HX_0^6/x$ after summing, which is acceptable since
$H\le W x^{2/5}$. The second term is determined by $b$ and
the fixed parameters and classes.

Treat the signs of $h$ separately and use partial summation.
For $T=M/(g r_1r_2)$ and $y\ge1$ we have
$\abs{\frac{\dd}{\dd y}\wh\psi(\pm yT)}\ll_\psi 1/y$ uniformly.
Thus at the cost of a logarithm it is enough to bound sums
with a common cutoff on $|h|$ and an extra bounded coefficient
in $r_1,r_2$. We include $R^2/(r_1r_2)$ in this coefficient.
The prefactor left outside the sum is $M/(gR^2)$.

\subsect{Transferring the chosen divisor}
Set
\begin{equation}\label{chosen}
         d=d(b)=\frac{d_*(V b)}{(d_*(V b),V)} .
\end{equation}
This divides $b$, and it differs from $d_*(Vb)$ by a factor
at most $W^2$. Split into dyads $d\sim D$, beginning with
$D=1/2$. By \eqref{support} or \eqref{supportlog},
\begin{equation}\label{margins}
  \frac{Z_1 D}N\le U_0^{-1},\qquad
  \frac{N^6}{xD} Z_1^{64/25}\le 2 W^2 x^{-\eps}.
\end{equation}
No division of the coefficient $\alpha_n$ into factors was used.

\section{Keeping the divisor in the second square}\label{sec:label}

In this and the next two sections write $A\prec B$ for
\[
           |A|\ll_{\kappa,\rho} x^\kappa X_0^{C'}B
                      \qquad\text{for every }\kappa>0 ,
\]
where $C'$ is an absolute constant independent of $\rho,\kappa$.
Only a bounded number of these losses will be combined.

\subsect{Separating prime factors}
Partition the pairs $(b,c)$ into $O(\mathcal R)$ sets so that
\begin{equation}\label{cross}
           (b,c')=1\quad\text{for all }(b,c),(b',c')
                                     \text{ in the same set}.
\end{equation}
This is the coprimality partition used in the dispersion
method. In \cite[Lemma 13.2 in the preprint]{MayI},
Maynard refers to \cite[Lemme 6]{Fou84} for this device.
We give the argument with the loss we require.
Color the primes
independently red or blue with equal probabilities. Each pair
is separated with all prime factors of $b$ red and all those
of $c$ blue with probability $2^{-\omega(bc)}\ge1/(\tau(n)\tau(u))$,
where $\omega$ counts distinct prime factors. By the union
bound over at most $O(x^2)$ pairs with both coefficients
nonzero, $O(\mathcal R)$ colorings suffice
to cover them all. Assign each pair to the first suitable
coloring. This choice is independent of $r_1,r_2$.

\subsect{The sum to estimate}
For the fixed data it remains to bound
\begin{equation}\label{F}
 \mathcal F=
    \sum_{\substack{r_1,r_2\sim R\\(r_1,r_2)=1}}^{\dagger}
       \lambda'_{r_1,r_2}
    \sum_{\substack{b,c,h\\(r_1,b)=(r_2,c)=1}}
           \xi_{b,c,h}\e_{b r_2}\left(ahk\ov{V c r_1}\right).
\end{equation}
The dagger retains the two prescribed unit classes modulo $V$.
The coefficients are $O(\mathcal R)$.
The inner triples satisfy \eqref{strip}, \eqref{cross},
$d(b)\sim D$ and $0<|h|\le H$, and $gk=b_0b-c\ne0$.
All their further restrictions are included in $\xi$.
In particular $(b,g)=(c,g)=1$ concerns only the triples.
All other restrictions on the moduli alone, including
coprimality with $a$, are included in $\lambda'$.

Write the inner sum as a sum over $d\sim D$ followed by a sum
over $b,c,h$ with $d(b)=d$. Cauchy's inequality on
$(d,r_1,r_2)$ gives
\begin{equation}\label{second}
         |\mathcal F|^2\ll \mathcal R R^2 D\,\mathcal B,
\end{equation}
where $\mathcal B$ is the sum of the squares of the inner
absolute values at fixed $d,r_1,r_2$. We use smooth nonnegative
majorants $w_i(r_i/R)$ for the two intervals in $\mathcal B$,
keeping the dagger and $(r_1,r_2)=1$. Each $w_i$ can be taken
fixed with support in $[1/2,3]$. A saving over $R^2 N^4/D$
for $\mathcal B$ will give one over $R^2N^2$ for $\mathcal F$.

\begin{lem}\label{lem:shared}
For two triples in the expanded square put
\begin{equation}\label{shared}
       s=V c c',\qquad t=\frac{bb'}d,\qquad
       l=a\left(h k\frac{b'}d c'-h'k'\frac bd c\right).
\end{equation}
Their phase product, conjugating the second phase, is
$\e_{t r_2}(l\ov{s r_1})$. The joint coprimality condition,
in the two unit classes, is exactly $(s r_1,t r_2)=1$.
Moreover $d\mid t$.
\end{lem}

\begin{proof}
Both $b$ and $b'$ are multiples of $d$, so $t$ is a common
multiple and $t=d(b/d)(b'/d)$. The prime divisors of $t$ are
exactly those of $bb'$. Hence $(s,t)=1$ follows from
\eqref{cross} and $(bb',V)=1$. The conditions in the two sums
in \eqref{F} now give the stated equivalence.
The inverse of $s r_1$ modulo $t r_2$, multiplied by $c'$,
reduces to the inverse of $V c r_1$ modulo $b r_2$.
The other reduction uses $c$. The changes in denominator
multiply the two numerators by $b'/d$ and $b/d$ respectively.
\end{proof}

\subsect{The zero numerator}
Since $(b,c)=1$ and $gk=b_0b-c$, we have
$(k,b)=1$ and $(k,c)\mid b_0$. When $l=0$ we obtain
\[
            h k b'c'=h' k'bc,\qquad
                  b\mid h b',\qquad c\mid b_0 h c' .
\]
The two divisibilities use \eqref{cross}. Hence at fixed
$b,c,h$ there are at most $2(b,h)$ choices for $b'$ and
$2(c,b_0h)$ choices for $c'$, since $b'/b,c'/c\le2$.
The integer $h'$ is then determined as $k'\ne0$.
Here $d$ is already determined by $b$.

For any $w\ne0$, $\sum_{j\le 2N}(j,w)\le 2N\tau(|w|)$,
by summing over divisors. Thus the number of pairs of triples
with zero numerator is
\[
 \ll N^2\sum_{0<|h|\le H}\tau(|h|)\tau(b_0|h|)
               \ll \mathcal R N^2 H,
\]
by the divisor second moment and $\tau(b_0)\le\tau(n)$
for any contributing $n$.
Consequently the part $\mathcal B_0$ with zero numerator satisfies
\begin{equation}\label{diagonal}
          \mathcal B_0\ll R^2 N^2 H \mathcal R,\qquad
          \frac{\mathcal B_0}{R^2N^4/D}\ll\mathcal R \frac{W Z_1D}{N}.
\end{equation}

\section{Recovering the divisor in the coefficients}\label{sec:coefficients}

In the part $\mathcal B_{\ne0}$ fix the sign of $l$ and conjugate
if necessary. Group by $|l|,s,t$ as in \eqref{shared}, summing also
over $d$. Denote the resulting coefficients by $\gamma_{|l|,s,t}$.
The sign and the fixed data are suppressed.

\begin{lem}\label{lem:energy}
For either sign we have
\begin{equation}\label{energy}
            \|\gamma\|_2^2\ll x^{o(1)}
                  \left(\frac{N^4 H^2}D+N^2 H^3\right)
                    \prec \frac{N^4 H^2}D .
\end{equation}
\end{lem}

\begin{proof}
Given $s,t$, the divisor $d$ must divide $t$ by
Lemma~\ref{lem:shared}. Factoring $dt$ and $s/V$ then gives
at most $x^{o(1)}$ choices for the entire tuple
$(d,b,b',c,c')$. Apply Cauchy's inequality to these choices.
It remains to count collisions of $(h,h')$ and $(j,j')$ for
a fixed tuple, summed over all tuples. The equation is
\begin{equation}\label{collision}
          (h-j) k b'c'=(h'-j')k'bc.
\end{equation}
If $h=j$ then $h'=j'$. There are at most
\[
       \ll \sum_{d\sim D} (N/d)^2 N^2 H^2
                      \ll N^4 H^2/D
\]
such choices. Otherwise $bc\mid b_0(h-j)b'c'$ by the
coprimality argument used in \eqref{diagonal}. Fix
$b',c',h,j,h'$. This gives at most $x^{o(1)}$ possibilities
for $b,c$ and hence for $d$. Equation~\eqref{collision}
determines $j'$. This proves the first bound of \eqref{energy}.
The second follows from $HD/N^2\le W/U_0\le 1$
by \eqref{margins}.
\end{proof}

The dependence of the denominator on the chosen divisor has
now been used twice. The short ranges of $b/d$ and $b'/d$
reduce the number of identical pairs in \eqref{collision}.
Recovering $d$ as a divisor of $t$ allows a single squared norm
after summing back over the choices.

\subsect{The spectral estimate}
Here is the form of \cite[Theorem 1.8]{Licht} that we use.
For clarity we retain the names $s,t$ from \eqref{shared}.
Suppose $\gamma$ is supported on $1\le l\le L$, $s\sim S$,
$t\sim T$, $(s,t)=1$ and $(t,V)=1$. With the same restrictions
on classes in $r_i$ as in \eqref{F},
\begin{equation}\label{DI}
 \Bigg|\sum_{l,s,t}\gamma_{l,s,t}
   \sum_{\substack{r_1,r_2\\ (s r_1,t r_2)=1}}^\dagger
       w_1(r_1/R)w_2(r_2/R)
          \e_{t r_2}\left(l\ov{s r_1}\right)\Bigg|
               \prec J\|\gamma\|_2,
\end{equation}
where $\theta=7/32$ and
\begin{align*}
  J^2={}&RT(L+ST)(R+RS)+LST+R^2 LS \\
      &+ RT(R^2\sqrt S)^{2\theta}
             (L+ST)^{1-\theta}(R+RS)^{1-2\theta}.
\end{align*}
Here the parameters are polynomially bounded in $x$ and $V\le W^2$.
In the notation of \cite{Licht}, take
$(C,D,N,R,S)=(R,R,L,S,T)$ up to constant factors in the
first two entries. Use $c=r_2$, $d=r_1$ there and $q_0=V$.
The multiplier denoted by $a$ in that theorem is $1$.
Our integer $a$ has already been included in $l$. Thus only
the term $n''=1$ occurs in the sum over $n''$ in (1.9) there.
The condition $(V s r_1,t r_2)=1$ is automatic from the
conditions displayed here. All powers of $q_0$, including the external factor
$q_0^{3/2}$ in (1.8), are allowed by $\prec$. The fixed smooth weights can be partitioned into
a bounded number of smooth pieces supported in dyads, and
smooth cutoffs equal to $1$ can be inserted in the other
variables. Thus the derivative hypotheses hold with arbitrarily
small positive loss.

\section{The gain and the conductor cutoff}\label{sec:saving}

\subsect{The nonzero numerators}
Apply \eqref{DI} to $\mathcal B_{\ne0}$. Up to factors bounded
above and below by fixed powers of $X_0$ and absolute constants,
we may use
\begin{equation}\label{LST}
             S=N^2,\qquad T=N^2/D,\qquad L=Z_1 N^4/D.
\end{equation}
Indeed $c,c'\sim N/v$, $b,b'\sim N/V$ and
$|k|,|k'|\le 2N$. Equations \eqref{shared} and $|a|\le X_0$
give an upper bound $8X_0^2 Z_1 N^4/D$ up to an absolute constant
for $|l|$. Split $s,t$ into dyads and use the largest needed
upper bound on $|l|$. All powers in the expression for
$J^2$ are nonnegative. It is therefore enough to use
\eqref{LST} inside $\prec$.

Here $L=Z_1 S T\ge ST$, and the first term of $J^2$ dominates
the second and third. Dividing the last term by the first
gives at most $(R^2/(S L))^\theta$. Consequently, for
$Y=N^3/\sqrt{xD}$,
\begin{align}
  J&\prec R\sqrt{Z_1}\frac{N^4}{D}
                  \left(1+\left(\frac{R^2}{SL}\right)^{\theta/2}\right)
          \prec R\sqrt{Z_1}\frac{N^4}{D}(1+Y^{-\theta}).
                                                        \label{J}
\end{align}
In particular the placement of $d$ on the $b$ side has kept $S$
at size $N^2$ in $R^2/(SL)$.

Using Lemma~\ref{lem:energy}, $H=Z_1NW$ and \eqref{R} now gives
\begin{equation}\label{ratio}
   \frac{|\mathcal B_{\ne0}|}{R^2N^4/D}
        \prec \frac{Z_1^{3/2}N^3}{R\sqrt D}(1+Y^{-\theta})
        \prec Z_1(Y+Y^{1-\theta}).
\end{equation}
This and \eqref{diagonal} give the two bounds of
\eqref{preview} with $Z_1$.
By \eqref{margins}, $Z_1D/N\le 1/U_0$ and
\[
       Z_1Y^{1-\theta}
        =\left(\frac{N^6}{xD} Z_1^{64/25}\right)^{25/64}
               \le (2W^2x^{-\eps})^{25/64}.
\]
Thus $Y\le1$ for small enough $\rho$, and the term $Z_1Y$
satisfies the same upper bound.

\subsect{Combining the two terms}
The bound with $\prec$ can be used on the nonzero numerators,
where there is a power margin. For the zero numerator keep
the explicit dependence on $W$ in \eqref{diagonal}.
Thus by \eqref{second},
\[
  \frac{|\mathcal F|}{R^2 N^2}
       \ll \mathcal R (W/U_0)^{1/2}
                         +x^{-25\eps/128+o(1)}X_0^{C'}
\]
with an absolute $C'$. Restoring $M/(gR^2)$ and summing
over at most $W^7$ fixed data, the dyads and the coprimality
partition gives
\begin{equation}\label{balance}
  \frac{\mathcal S}{MN^2}\ll
    \mathcal R\left(W^{-1/4}+W^8 U_0^{-1/2}\right)
   +x^{o(1)}\left(x^{-1/5}X_0^7
               + x^{-25\eps/128}X_0^{C''}\right)
\end{equation}
for an absolute $C''$. The first term includes the discarded
pairs in Section~\ref{sec:projection}. The term with $x^{-1/5}$
covers the elementary errors in \eqref{common} and \eqref{poisson}.

Choose $\rho$ sufficiently small in terms of $\eps$. For
$W=X_0$, $U_0=x^\eps$, every term gives a power saving.
One more square root and summation over the dyads prove
Theorem~\ref{th:project}. For $W=\Lx^C$, $U_0=\Lx^E$, first
allow for the loss in $\mathcal R$ and the divisor second
moment for $\beta$, as well as a logarithm for the dyads.
Then take $C$ sufficiently large in terms of $A,B$ to handle
$W^{-1/4}$, and $E$ sufficiently large in terms of $A,B,C$
to handle $W^8 U_0^{-1/2}$. The small moduli in
Section~\ref{sec:square} are covered by the same choice of $C$.
This proves \eqref{poly}.

\subsect{Restoring the mean}
It remains to restore the characters with conductor $1<f\le W$.
For Theorem~\ref{th:sw} first treat $(\log x)^C<f\le W$ by
Lemma~\ref{lem:sieve} with $C$ sufficiently large.
For Theorem~\ref{th:poly} we already have $W=\Lx^C$.
In both cases we now use the original coefficients, without
the earlier truncation. For the other conductors write $q=fj$,
and suppose first that \eqref{sw} holds for $\alpha$.
For each nonprincipal primitive $\chi\bmod f$, summing by
classes and subtracting the mean in \eqref{sw} gives
\[
 \left|\sum_{n\sim N,(n,j)=1}\alpha_n\chi(n)\right|
           \ll_{A'} fN\tau(j)^{B'}(\log N)^{-A'} .
\]
Bound the $m$ sum by $M(\log x)^{O(1)}$. There are at most
$f$ characters per conductor. Since $1/\varphi(fj)\ll
(\log x)/(fj)$ and $\sum_{j\le x}\tau(j)^{B'}/j\ll(\log x)^{O(1)}$,
choosing $A'$ after $C$ gives any prescribed log saving.
The argument interchanges the two sequences if \eqref{sw}
holds on the long side.

\section{Decreasing regions}\label{sec:cuts}

\subsect{The estimates with prescribed support}
Let $\Omega$ be any decreasing region in the product of the
two dyads, independent of $q$. Theorem~\ref{th:project} and
\eqref{poly} continue to hold with summation restricted to
$\Omega$. To see this, divide each dyad into $J$ intervals of
equal length. Use the rectangular estimate on the boxes
contained in $\Omega$, by restricting the two coefficients.
At most $O(J)$ boxes meet both the region and its complement
at integer points. Indeed the final admissible $m$ is
nonincreasing as $n$ increases. Thus at most $O(x/J)$ pairs
remain for $J\le\min(M,N)$. By \eqref{atom}, \eqref{moments}
and Cauchy's inequality their contribution is
$\ll x J^{-1/2}\Lx^{O_B(1)}$. For the power saving take
$J$ of order $x^\kappa$ with $\kappa$ sufficiently small.
For \eqref{poly} take $J$ of order $\Lx^b$ with $b$ sufficiently
large in terms of $A,B$, then apply the rectangular estimate
with saving exponent $A+2b+1$. Choose $C$ and then $E$ for
this last exponent. This order of choice will also be used
in the following sections.

For the restoration of characters of conductor at most
$\Lx^C$, each slice of $\Omega$ is an interval. Fix the
variable opposite the one satisfying the interval version of
\eqref{sw} and use the argument of Section~\ref{sec:saving}.
For larger conductors we give a version of Lemma~\ref{lem:sieve}
which will also be used to pass to arbitrary supports.

\subsect{Rectangles at one depth}
List the integers of the $m$ dyad in increasing order and
extend the list by zero weights at the end to reach a power
of two. For each $n$ the permitted $m$ form a prefix. Partition
the prefix into maximal binary intervals of the extended list.
There is at most one at each depth $h$, including depth zero.
For an interval $J_i$ at that depth let $I_i$ be the set of
$n$ using it. The rectangles $I_i\times J_i$ partition the
region over all depths. At any one depth the $I_i$ are disjoint
and so are the $J_i$. Each $J_i$ has length $O(M2^{-h})$.

Write $q=fj$ and fix $j$. For any coefficients on the original
dyads define
\[
 A_i(\chi)=\sum_{\substack{n\in I_i\\(n,j)=1}}\alpha_n\chi(n),
 \qquad
 B_i(\chi)=\sum_{\substack{m\in J_i\\(m,j)=1}}\beta_m\chi(m).
\]
Coprimality to $j$ is required on both sides. Write
$\mathfrak S_U G=\sum_{f\sim U}(f/\varphi(f))
                      \sum_{\chi\bmod f}^* G(\chi)$
where the star denotes primitive characters and the sum over
$f$ may also be restricted to a subinterval. By the
multiplicative large sieve and disjointness,
\begin{align}
  \mathfrak S_U\sum_i |A_i|^2
       &\ll (N+U^2)\sum_{n\sim N}|\alpha_n|^2, \label{alphaLS}\\
  \mathfrak S_U\sum_i |B_i|^2
       &\ll (M2^{-h}+U^2)\sum_{m\sim M}|\beta_m|^2. \label{betaLS}
\end{align}
In the first inequality extend each short sequence by zeros
to the whole $n$ dyad. Apply Cauchy's inequality in $i$
and over the characters and conductors. Since
\[
       \frac1{\varphi(fj)}\le
           \frac{1}{U\varphi(j)}\,\frac f{\varphi(f)}
                    \qquad(f\sim U),
\]
summing over $j\le x$ and the $O(\log x)$ depths proves
Lemma~\ref{lem:sieve} for the region, allowing powers of
$\Lx$ there. This completes the extension through
Theorem~\ref{th:poly}.

\subsect{When logarithms matter}
For $q\sim Q$ the sum over $j$ costs only
\begin{equation}\label{jsum}
   \sum_{Q/(2U)<j\le 2Q/U}\frac{1}{\varphi(j)}\ll1
\end{equation}
by the divisor expansion of $j/\varphi(j)$. Moreover, if
$U\le x^{\sigma/4}$ and $M\ge x^{4/5}$, then
\begin{equation}\label{depth}
       \sum_{0\le h\ll\log x} (M2^{-h}+U^2)^{1/2}\ll\sqrt M .
\end{equation}
This will remove the losses from both sums in our final
estimate for bounded coefficients.

\section{A prime in a short range of exponents}\label{sec:sifted}

We turn to Theorem~\ref{th:all}. Its proof uses the freedom
to split the support before imposing any \SW{} condition.
Put $Z=\max(1,4Q^2/x)$ to cover $2Q$. Take
$\eps=\sigma$ in Theorem~\ref{th:poly} with the exponent
$A=2$ and $B=0$. Fix admissible absolute $C$ and $E>C$,
allowing for the region in Section~\ref{sec:cuts}, and
write $W=\Lx^C$. We may take $\rho<\sigma/4$.
When $N\le x^{0.16}$, condition \eqref{supportlog} holds with
$d_*(n)=1$. Indeed the exponent at the lower end is at most
$6(0.16)-1+(1+64/125)\sigma+o(1)<0$, while
$N/(Z\Lx^E)\gg x^{4\sigma/5}\Lx^{-E}$.

Now let $N>x^{0.16}$ and set
\[
  Y_0=Z\Lx^{E+2},\qquad
  \mathcal P=\{p\text{ prime}:Y_0\le p\le x^\sigma\},\qquad
                    \omega=\frac{T(Q)}{\sigma\Lx}.
\]
We have $W<Y_0<x^\sigma$ and $\log Y_0\ll T(Q)$. If $n$ has a
prime divisor $p\in\mathcal P$, choose $d_*(n)=n/p$.
Then $Nx^{-\sigma}<d_*(n)\le 2N/Y_0$. The lower endpoint
in \eqref{supportlog}, divided by $N$, is at most
\[
       4^{64/25} x^{-5\sigma+(1+64/125)\sigma}<x^{-\sigma}
\]
for $x$ large. The upper endpoint exceeds $2N/Y_0$.
Theorem~\ref{th:poly} thus gives a bound $\ll x\Lx^{-2}$
on this part for $F=W$. The constant in this error may
depend on $\sigma$, which is harmless since
$\Lx^{-2}=o_\sigma(\omega)$.

\begin{lem}\label{lem:sifted}
Let $\cK$ be the set of all $n\sim N$ without a prime divisor
in $\mathcal P$. Uniformly for $1\le f\le W$ and all
$b\bmod f$ one has
\begin{equation}\label{count}
             \#\{n\in\cK:n\equiv b\bmod f\}
                       \ll\omega\frac N f
\end{equation}
with an absolute constant for sufficiently large $x$ in terms
of $\sigma$.
\end{lem}

\begin{proof}
We give the short upper-bound sieve argument to track the
constant. Put $D_0=N^{1/4}$, let $\mathcal U$ consist of the
squarefree integers up to $D_0$ formed from $\mathcal P$,
including $1$, and put $G=\sum_{d\in\mathcal U}1/\varphi(d)$.
The mass without the size restriction is
\[
   \prod_{p\in\mathcal P}(1-1/p)^{-1}
                  \sim \frac{\sigma\Lx}{\log Y_0}\gg\omega^{-1}.
\]
For the probability measure obtained by normalizing the
unrestricted mass, the expectation of $\log d$ is
$\sum_{p\in\mathcal P}(\log p)/p\le\sigma\log x+O(1)$
by Mertens' estimates. Since $\log D_0\ge(\log x)/25$ and
$\sigma\le1/100$, at least half the mass remains for $x$
large. Thus $G\gg\omega^{-1}$.

Define real weights supported on $\mathcal U$ by
\[
    \sum_{\substack{d\in\mathcal U\\ r\mid d}}\lambda_d/d
                     =\frac{\mu(r)}{\varphi(r)G}
                     \qquad(r\in\mathcal U).
\]
M\"obius inversion gives $\lambda_1=1$ and
$|\lambda_d|\le d/\varphi(d)$. Expanding
$(d,e)=\sum_{r\mid d,\,r\mid e}\varphi(r)$ gives
\[
            \sum_{d,e}\frac{\lambda_d\lambda_e}{[d,e]}=1/G.
\]
Use $(\sum_{d\mid n}\lambda_d)^2$ to majorize the indicator of
$\cK$ within the dyad. As every $d\in\mathcal U$ is coprime to
$f$, the class count is at most $N/(fG)+O(D_0^2 x^{o(1)})$.
The error is acceptable since $f\le W$.
\end{proof}

In particular $|\cK|\ll N\omega$. For the congruence
indicator alone, summing $M/q+1$ for each $n\in\cK$ gives
a bound $\ll x\omega$ on one dyad. One needs the
same order for the full projection \eqref{low}. Counting its
characters one at a time would introduce a loss depending
on $W$.

\section{The projection on the sifted set}\label{sec:effects}

\subsect{Proof of Theorem~\ref{th:all}}
First take $F=W$. It remains to estimate the full projection
on the sifted set $\cK$ when $N>x^{0.16}$. Use the rectangles
and notation of Section~\ref{sec:cuts} with $\alpha$ restricted
to $\cK$. At a fixed depth and for $f\le W$, extend the sum
to all characters and use orthogonality. Since the $I_i$ are
disjoint, Lemma~\ref{lem:sifted} gives
\begin{equation}\label{classenergy}
   \sum_{\chi\bmod f}^{*}\sum_i |A_i(\chi)|^2
     \le\varphi(f)\sum_{b\bmod f}
                \big(\#\{n\in\cK:n\equiv b\bmod f\}\big)^2
                  \ll \omega^2 N^2 .
\end{equation}
As $\sum_{f\sim U} f/\varphi(f)\ll U$ for $U\ge1/2$,
we obtain $\mathfrak S_U\sum_i|A_i|^2\ll U\omega^2 N^2$
on the block $f\sim U$, $f\le W$. Keep primitivity in the
long sum and apply \eqref{betaLS}. By Cauchy's inequality,
\eqref{jsum} and \eqref{depth}, after summing over $j$
and the depths this costs
\[
        \ll \frac1U(\sqrt U\omega N)\sqrt M\,\sqrt M
                         =\frac{x\omega}{\sqrt U}.
\]
Sum over dyadic $U\ge1/2$ to obtain $O(x\omega)$.
With the preceding section this proves the required bound
for $F=W$.

To change $W$ to any $1\le F\le x^\rho$, estimate the band
between the cutoffs on the two original sequences.
Now use \eqref{alphaLS} instead of \eqref{classenergy}.
Since $U^2\le N$ the first root is $\ll N$, so this costs
$O(x/U)$ per block. Summing from $U=\min(F,W)$ and using
$W^{-1}\le\Lx^{-2}$ proves \eqref{unrestricted}.

\subsect{Proof of Corollary~\ref{cor:all}}
Apply Theorem~\ref{th:all} with $F=\Lx^2$. Restore the
nonprincipal characters up to this conductor by \eqref{sw}
as in Section~\ref{sec:saving}, with the interval convention
in Section~\ref{sec:cuts}. This proves the dyadic bound.
Up to $\sqrt x/\Lx^D$ for a sufficiently large fixed $D$,
Lemma~\ref{lem:sieve} and the same restoration, with a larger
power of $\Lx$ for the split in conductor, give
$O(x\Lx^{-2})$ in total. Above this point $O(T(Q))$ dyads
suffice, giving \eqref{alldyads}.

\subsect{An exceptional support}
The logarithmic margin gives a more precise description of the
remaining coefficients in a range containing $x^{1/6}$.
The next statement is uniform in $Z$, including $Z=1$.

\begin{cor}\label{cor:prime}
Suppose $x^{0.16630}\le N\le x^{0.18}$, $1\le Z\le x^{0.0005}$
and both coefficients are divisor-bounded. Assume \eqref{sw}
on $\beta$. For every $A>0$ there is $E$ such that
\eqref{conclusion} holds with the sum over $n$ restricted to
the complement of
\[
  \{n\sim N:n=p u,\ p\text{ prime},\ u\le2Z\Lx^E\}.
\]
Here $1\le |a|\le x^\rho$ for a sufficiently small absolute
$\rho>0$. The decreasing region convention also applies.
\end{cor}

\begin{proof}
Use Theorem~\ref{th:poly} with $\eps=0.0001$ and choose $E$
as there. The lower endpoint in \eqref{supportlog} is at most
$x^{0.08138}$. The upper endpoint $N/(Z\Lx^E)$ is greater
than $x^{0.164}$ for all sufficiently large $x$. Outside
the displayed set every prime factor is at most this upper
endpoint. If one of them is at least $x^{0.082}$, take it
for the divisor. Otherwise multiply successive prime factors,
with multiplicity, until reaching $x^{0.082}$. The product
is less than $x^{0.164}$. In either case \eqref{supportlog}
holds. The condition on $\beta$ is unaffected by restricting $n$.
\end{proof}

For the numerical example of the abstract, take the slightly
wider window $[x^{0.082},x^{0.1794}]$ at $N=x^{0.18}$. It
satisfies \eqref{support} with $\eps=0.00005$.
If $n$ has no divisor in this interval, it has a prime
factor greater than $x^{0.1794}$. Indeed, otherwise every
prime factor would be below $x^{0.082}$. The first partial
product reaching $x^{0.082}$ would be below $x^{0.164}$.
Thus the remaining integers are of the form $p u$ with $p$
prime and $u\le 2x^{0.0006}$. Theorem~\ref{th:project} permits
one to separate the two supports even if the original \SW{}
condition does not survive the separation. Estimating the
prime part with an arbitrary power of the logarithm saved
is a further problem. In particular at $N=x^{1/6}$,
if the support consists of primes and $Z$ is a fixed
positive power of $x$, neither $1$ nor the prime itself
can serve as $d_*(n)$. The estimate for all bounded
coefficients has insufficient precision to make up for
this missing case.

\subsect{Acknowledgement}
I thank Runbo Li for suggesting the problem of balanced
bilinear sums in a fixed residue class beyond the square root
for unrestricted moduli. The search for applications to products
of primes led me to the shorter variable studied here.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The supplement \texttt{MarkedDivisor.lean}
checks identities in the two phase calculations, the
divisibilities for zero numerators and for collisions,
and selected exponent inequalities. Separate finite tests
concern the complete periods of the projections, modular
phases, multiplicities, the upper bound sieve and the
partition of decreasing regions. These checks do not establish the analytic
estimates. The proofs are proposed arguments.
No part is claimed to have been verified and understood by a human.

\end{document}